\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{booktabs,enumitem,xcolor}
\usepackage[letterpaper,textwidth=5.9in,textheight=8.5in,centering,headheight=15pt,headsep=17pt,footskip=30pt]{geometry}
\usepackage{microtype}
\definecolor{mrink}{HTML}{173A48}
\usepackage[colorlinks=true,linkcolor=mrink,citecolor=mrink,urlcolor=mrink,bookmarksnumbered=true]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Tr}{T}
\newcommand{\Nzero}{N^{0}}
\newcommand{\eps}{\varepsilon}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\set}[1]{\{#1\}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cU}{\mathcal{U}}
\setlist[enumerate]{itemsep=2pt,topsep=4pt}
\setlist[itemize]{itemsep=2pt,topsep=4pt}
\hypersetup{pdfauthor={Kevin Cui},pdftitle={The scope of Mason's rank conjecture for symmetric powers of matroids},pdflang={en-US}}

\begin{document}
\begin{center}
{\LARGE\bfseries The scope of Mason's rank conjecture\\[3pt] for symmetric powers of matroids\par}
\medskip
{\large\href{https://orcid.org/0009-0000-7935-6525}{Kevin Cui}\par}
\smallskip
{\small 3 January 2027\par}
\end{center}

\begin{abstract}
Mason asked whether a symmetric quasi-power of degree $k$ of a matroid $M$ of rank $r$ must have rank $\binom{r+k-1}{k}$ whenever, for every flat $F$ of $M$, the words meeting $F$ form a flat. Jackson and Tanigawa proved this for $k=2$ and disproved it in general for $k\ge 3$. We study for which matroids and degrees the implication survives. In degree three it holds for every connected matroid, confirming a suggestion of Jackson and Tanigawa. Among matroids that possess a third symmetric power, it holds in degree three exactly when $M$ has at most one connected component, or two components one of which has rank one. For the uniform matroid $U_{r,n}$ with $r\ge 3$ and any $k\ge 2$, it holds if and only if $n-r\ge k-2$. Finally, every matroid of rank $r\ge 3$ with $n$ parallel classes that is representable over some field fails the implication in every degree $k\ge n-r+3$. Matroids of rank at most two satisfy it in every degree.
\end{abstract}


\section{Introduction}\label{sec:intro}

Let $M$ be a loopless matroid of rank $r$ on a finite set $E$, represented by vectors $(v_e)_{e\in E}$ spanning a vector space $V$. The products $v_{e_1}\cdots v_{e_k}$ in the $k$-th symmetric power $\Sym^k V$ define a matroid on the set $\Sym^k(E)$ of unordered words of length $k$ over $E$. This matroid has three features that can be stated without coordinates. Fixing $k-1$ letters gives a copy of $M$, and more generally the restrictions to the words containing a fixed subword depend only on the length of that subword. Its rank is
\[
h(r,k)=\binom{r+k-1}{k}=\dim \Sym^k V .
\]
And for every flat $F$ of $M$, the set $A_k(F)$ of words having at least one letter in $F$ is a flat.

Lov\'asz \cite{Lov} and Mason \cite{Mas} used such features to define symmetric powers of arbitrary matroids. Following Anderson \cite[Definition~2.12]{And} and Jackson and Tanigawa \cite[Section~1.1]{JT}, a matroid $N$ on $\Sym^k(E)$ with the first feature is a \emph{$k$-th symmetric quasi-power} of $M$. Its rank is at most $h(r,k)$ \cite[Proposition~2.17]{And}, and it is a \emph{$k$-th symmetric power} if equality holds. The third feature is the \emph{flat condition}. Mason defined symmetric powers as quasi-powers satisfying the flat condition \cite[pp.~551--552]{Mas}. He noted that Lov\'asz had also imposed the rank condition, suspected that the rank condition was a consequence of the others, and listed this as an open question \cite[pp.~552, 554]{Mas}.

Interest in matroid products has revived through their connections with tropical ideals \cite{DR,And} and with representability \cite{BGILMS,BGILPS}. In particular, the tropical linear space of $M$ is the variety of a tropical ideal exactly when $M$ has a symmetric power in every degree \cite[Theorem~1.4]{And}. Anderson proved that every symmetric power satisfies the flat condition \cite[Proposition~2.21]{And}, stated the converse as a conjecture \cite[Conjecture~2.22]{And} (see also \cite[Conjecture~2.3.13]{AndT}), and reported that substantial effort had produced no progress on it. Jackson and Tanigawa \cite{JT} named the statement \emph{Mason's rank conjecture}\footnote{In \cite[Conjecture~1.1]{JT} the rank is printed as $\binom{\operatorname{rank} M+1}{k}$. The intended value $\binom{\operatorname{rank} M+k-1}{k}$ appears in the same section of \cite{JT}, in \cite[Conjecture~2.22]{And} and in \cite[p.~552]{Mas}.} and settled it. The conjecture holds for every matroid when $k=2$ \cite[Theorem~2.1]{JT}. For each $k\ge 3$ it fails for free matroids on at least three elements \cite[Theorems~2.3(b) and~4.1]{JT}. For uniform matroids other than free matroids it holds when $k=3$ \cite[Theorem~2.5(a)]{JT}, but it fails for $U_{n-1,n}$ with $n\ge 4$ when $k=4$ \cite[Theorems~2.5(b) and~4.3]{JT}. (Mason's companion question on freest powers \cite[Question~7.1]{JT} was answered negatively by Huang, Wang and Wang \cite{HWW}.)

This leaves the question of which pairs $(M,k)$ satisfy the conjecture. In their concluding remarks, Jackson and Tanigawa observed that further counterexamples in degree three arise by taking the direct sum of a matroid having a third symmetric power with a free matroid, and wrote that ``it is even conceivable that third symmetric powers of every connected matroid satisfy Mason's rank conjecture'' \cite[Section~7.1]{JT}.

\subsection{Results}

We say that $M$ \emph{has the Mason property in degree $k$} if every $k$-th symmetric quasi-power of $M$ that satisfies the flat condition has rank $h(r,k)$. Since the converse always holds, this says precisely that Mason's rank conjecture is true for the pair $(M,k)$. Throughout, $M$ is a finite loopless matroid of rank $r$.

\begin{theorem}\label{thm:A}
Let $M$ be connected. Every matroid $N$ on $\Sym^3(E)$ that satisfies the flat condition has rank at least $h(r,3)$. If $N$ is also multilinear with respect to $M$, then its rank equals $h(r,3)$. In particular, $M$ has the Mason property in degree three.
\end{theorem}

This confirms the suggestion of Jackson and Tanigawa. The lower bound uses only the flat condition.

\begin{theorem}\label{thm:B}
Let $M_1,\dots,M_t$ be the connected components of $M$, with ranks $r_1,\dots,r_t$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $t\le 1$, or $t=2$ and $\min(r_1,r_2)=1$, then $M$ has the Mason property in degree three.
\item Otherwise, for every $k\ge 3$ and every $k$-th symmetric power $\Nzero$ of $M$, there is a $k$-th symmetric quasi-power $N$ of $M$ of rank $h(r,k)-1$ that satisfies the flat condition, agrees with $\Nzero$ on every slice, and is a weak image of $\Nzero$.
\end{enumerate}
\end{theorem}

Thus, among matroids possessing a third symmetric power, which include all representable matroids, the definitions of Mason and Anderson agree in degree three exactly in the cases listed in (a). Part (a) needs no existence hypothesis. Part (b) does, and the restriction matters: a matroid with no third symmetric quasi-power satisfying the flat condition has the Mason property vacuously (Remark~\ref{rem:vacuous}). Theorem~\ref{thm:B} also shows that adding a single coloop to a connected matroid preserves the property in degree three, which delimits the direct-sum construction mentioned in \cite[Section~7.1]{JT}. In the two-component case of (a), the isomorphism between slices is essential (Proposition~\ref{prop:slices}).

\begin{theorem}\label{thm:C}
Let $r\ge 3$, $k\ge 2$ and $n\ge r$. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $U_{r,n}$ has the Mason property in degree $k$.
\item $n-r\ge k-2$.
\item Every matroid on $\Sym^k(E)$ that satisfies the flat condition with respect to $U_{r,n}$ has rank at least $h(r,k)$.
\end{enumerate}
When $n-r\le k-3$, a counterexample of rank $h(r,k)-1$ is obtained from $\Sym^k(\QQ^r)$ by passing to the quotient by a one-dimensional subspace.
\end{theorem}

The threshold is consistent with all cases known from \cite{JT}: it is vacuous for $k=2$, excludes only free matroids for $k=3$, and excludes $U_{n-1,n}$ for $k=4$.

\begin{theorem}\label{thm:D}
Let $M$ be representable over some field, with rank $r\ge 3$ and $n$ parallel classes. Then $M$ does not have the Mason property in any degree $k\ge n-r+3$.
\end{theorem}

The negative half of Theorem~\ref{thm:C} is a special case of Theorem~\ref{thm:D}, and the positive half shows that the constant $n-r+3$ cannot be lowered in general. Combined with the fact that matroids of rank at most two have the Mason property in every degree (Proposition~\ref{prop:rank2}), Theorem~\ref{thm:D} gives the following.

\begin{corollary}\label{cor:D}
A representable matroid has the Mason property in every degree if and only if its rank is at most two.
\end{corollary}

\subsection{Methods and precedents}

The lower bounds in Theorems~\ref{thm:A}--\ref{thm:C} rest on what we call \emph{growth sequences}: ordered lists of words in which each word is separated from all earlier words by a single flat of $M$. The flat condition alone makes the words of such a list independent. The principle goes back to Feinberg's work \cite{Fei}. As described by Mason \cite[pp.~552--553]{Mas}, Feinberg considered sets that are $k$-independent in degrees. There the points of a set are ordered, each point is separated from the points on one side of it by at most $k$ hyperplanes, and the flat condition implies that the corresponding pure powers $x^k$ are independent \cite[Theorem~4.1]{Mas}. Baclawski and White studied the unordered form of this notion and its dual form in terms of circuits \cite[Section~2]{BW}. Our sequences use one flat per step, allow arbitrary words, and are constructed with the full length $h(r,k)$. In the language of \cite{JT}, they isolate the part of the arguments in \cite[Lemmas~6.1 and~6.2]{JT} that relies only on the dual of the flat condition. For connected matroids we build them along an ear decomposition of the dual matroid.

The counterexamples in Theorem~\ref{thm:B}(b) truncate by one the union of the blocks of words that meet exactly two components. For $U_{3,3}$ in degree three this recovers the construction of \cite[Theorem~4.1]{JT}. Mason had anticipated that a symmetric power of a direct sum splits into blocks indexed by types \cite[p.~552]{Mas}. The counterexamples for Theorems~\ref{thm:C} and~\ref{thm:D} kill a generic vector lying in the intersection of the subspaces $H\cdot\Sym^{k-1}V$ over all hyperplanes $H$. The key input is the linear independence of evaluation functionals in sufficiently high degree, an instance of the classical fact that finitely many points impose independent conditions on forms of high degree; compare \cite[Proposition~1]{BW}.

\subsection{Organisation}

Section~\ref{sec:prelim} collects definitions and basic lemmas. Section~\ref{sec:connected} proves Theorem~\ref{thm:A} and Section~\ref{sec:class} proves Theorem~\ref{thm:B}. Section~\ref{sec:higher} treats higher degrees, proving Theorems~\ref{thm:C} and~\ref{thm:D}. Section~\ref{sec:further} records consequences and open questions, and Section~\ref{sec:checks} describes computational checks.

\section{Preliminaries}\label{sec:prelim}

\subsection{Definitions}

We follow \cite{Ox} for matroid terminology. For a matroid $M$ on $E$ we write $r_M$, $\cl_M$ and $M^*$ for its rank function, closure operator and dual, and $\rk(M)$ for its rank. We write $X\setminus v$ and $X\cup v$ for $X\setminus\set{v}$ and $X\cup\set{v}$. A matroid $Q$ on the same ground set as $P$ is a \emph{weak image} of $P$ if $r_Q\le r_P$ pointwise, and a \emph{quotient} of $P$ if $\cl_P(X)\subseteq\cl_Q(X)$ for all $X$. A quotient of the same rank as $P$ equals $P$ \cite[Proposition~1.3]{JT}.

For $k\ge 0$, let $\Sym^k(E)$ be the set of multisets of size $k$ with elements in $E$, called \emph{words}. We write concatenation multiplicatively, $\supp(\alpha)$ for the set of letters of $\alpha$, and $A\cdot B=\set{\alpha\beta:\alpha\in A,\ \beta\in B}$. For $X\subseteq E$ and $k\ge 1$ put $A_k(X)=X\cdot\Sym^{k-1}(E)$, the set of words meeting $X$. We set $h(r,k)=\binom{r+k-1}{k}$ for $r\ge 0$ and $k\ge 0$, so that $h(r,0)=1$ and $h(0,k)=0$ for $k\ge 1$. Recall that $h(r,k)=h(r,k-1)+h(r-1,k)$ for $r,k\ge 1$.

From now on $M$ is a loopless matroid of rank $r$ on $E$ and $N$ is a matroid on $\Sym^k(E)$ with $k\ge 1$. Loops can be removed without loss: every word containing a loop of $M$ is a loop of any quasi-power \cite[Remark~2.15]{And}, and every flat of $M$ contains all loops, so the flat condition is unaffected.

\begin{definition}\label{def:qp}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $N$ is \emph{multilinear} (with respect to $M$) if for every $\tau\in\Sym^{k-1}(E)$ the map $x\mapsto\tau x$ is an isomorphism from $M$ onto $N|_{\tau E}$.
\item $N$ is a \emph{$k$-th symmetric quasi-power} of $M$ if it is multilinear and, for all $1\le i<k$ and $\alpha\in\Sym^i(E)$, the matroid on $\Sym^{k-i}(E)$ pulled back from $N|_{\alpha\Sym^{k-i}(E)}$ along $\beta\mapsto\alpha\beta$ does not depend on $\alpha$. We denote this matroid by $N_{k-i}$, put $N_k=N$, and call $\alpha\Sym^{k-i}(E)$ a \emph{slice}. Thus $N_1=M$ when $E\ne\varnothing$.
\item $N$ satisfies the \emph{flat condition} if $A_k(F)$ is a flat of $N$ for every flat $F$ of $M$.
\item A \emph{$k$-th symmetric power} of $M$ is a $k$-th symmetric quasi-power of rank $h(r,k)$.
\end{enumerate}
\end{definition}

Each $N_j$ is itself a $j$-th symmetric quasi-power of $M$. Mason's axioms \cite[pp.~551--552]{Mas} can be read as imposing the flat condition at every level; Lemma~\ref{lem:slice} shows that this reading gives the same objects.

If $M$ is represented by vectors $(v_e)$ spanning $V$, the matroid of the products $v_\alpha=\prod_{e\in\alpha}v_e$ in $\Sym^k V$ is a $k$-th symmetric power of $M$ \cite[Section~2.2]{And}. We call it the \emph{linear} symmetric power.

\subsection{Basic lemmas}

\begin{lemma}[{compare \cite[Proposition~2.17]{And}}]\label{lem:upper}
Suppose that for every $\tau\in\Sym^{k-1}(E)$, $x\in E$ and $X\subseteq E$ with $x\in\cl_M(X)$ we have $\tau x\in\cl_N(\tau X)$. This holds if $N$ is multilinear.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every basis $B$ of $M$, the set $\Sym^k(B)$ spans $N$. Hence $\rk(N)\le h(r,k)$.
\item If $F$ is a flat of $M$ and $B\cap F$ is a basis of $F$, then $\Sym^k(B)\cap A_k(F)$ spans $A_k(F)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Replacing one letter $x$ of a word $\tau x$ by the elements of a set spanning $x$ in $M$ keeps the word in the closure. For (a), replace all letters outside $B$ one at a time. For (b), keep one letter $x\in F$ fixed while replacing the others, and finally replace $x$ using $B\cap F$.
\end{proof}

The same argument shows that if $x,y$ are parallel in $M$ and $N$ is multilinear, then $\tau x$ and $\tau y$ are parallel in $N$, so $x\Sym^{k-1}(E)$ spans $A_k(\cl_M(x))$.

\begin{lemma}\label{lem:slice}
Let $k\ge 2$ and let $N$ be a $k$-th symmetric quasi-power satisfying the flat condition. Then $N_{k-1}$ satisfies the flat condition.
\end{lemma}

\begin{proof}
Let $F$ be a proper flat of $M$ and choose $y\in E\setminus F$. Then $A_k(F)\cap y\Sym^{k-1}(E)=yA_{k-1}(F)$, and this intersection is a flat of the slice. The same device appears in the remark following \cite[Lemma~2.1]{HWW}.
\end{proof}

\begin{lemma}[{\cite[Proposition~2.21]{And}}]\label{lem:full}
Every $k$-th symmetric power satisfies the flat condition.
\end{lemma}

Anderson's proof uses tropical geometry. We include a direct one; compare \cite[Theorem~2.3(a)]{JT}.

\begin{proof}
By Lemma~\ref{lem:upper}(a), $\Sym^k(B)$ is a basis of $N$ for every basis $B$ of $M$. We induct on $k$. For $k=1$ we have $N=M$. Let $k\ge 2$. Taking $x\in B$ shows that $\Sym^{k-1}(B)$ is independent in $N_{k-1}$, so $N_{k-1}$ is a symmetric power and satisfies the flat condition by induction.

Let $F$ be a flat, $E'=E\setminus F$, $s=\rk(M/F)$, $B$ a basis of $M$ containing a basis of $F$, and $B'=B\setminus F$. By Lemma~\ref{lem:upper}(b), $\Sym^k(B')$ is a basis of $N'=N/A_k(F)$. We must show that $N'$ has no loops. Let $\alpha=x\beta\in\Sym^k(E')$ and choose $B'$ to contain $x$. Let $Q=(N_{k-1}/A_{k-1}(F))|_{\Sym^{k-1}(E')}$ and let $P$ be the pullback of $N'|_{x\Sym^{k-1}(E')}$ to $\Sym^{k-1}(E')$. Since $xA_{k-1}(F)\subseteq A_k(F)$, every closure relation of $Q$ holds in $P$, so $P$ is a quotient of $Q$. The set $\Sym^{k-1}(B')$ spans $Q$ by Lemma~\ref{lem:upper}(a) and is independent in $P$. Hence $P=Q$. By induction $\beta$ is not a loop of $Q$, so $\alpha$ is not a loop of $N'$.
\end{proof}

\subsection{Growth sequences}

Let $D=M^*$. A set $C\subseteq E$ is \emph{cyclic} in $D$ if $D|_C$ has no coloops, that is, if $C$ is a union of circuits of $D$. Equivalently, $E\setminus C$ is a flat of $M$. For a basis $Y$ of a restriction of $D$ and an element $w\notin Y$ of that restriction, $C(w,Y)$ denotes the fundamental circuit.

\begin{definition}\label{def:growth}
A \emph{growth sequence} of degree $k$ on $X\subseteq E$ is a finite list of pairs $(\alpha_i,C_i)$, $1\le i\le\ell$, such that $\alpha_i\in\Sym^k(X)$, each $C_i\subseteq X$ is cyclic in $D$, $\supp(\alpha_i)\subseteq C_i$, and $\supp(\alpha_j)\not\subseteq C_i$ whenever $j<i$. We call $C_i$ the \emph{witness} of $\alpha_i$.
\end{definition}

\begin{lemma}\label{lem:growth}
If $N$ satisfies the flat condition and $(\alpha_i,C_i)_{i\le\ell}$ is a growth sequence on $X$, then $\set{\alpha_1,\dots,\alpha_\ell}$ is independent in $N/A_k(E\setminus X)$. In particular, if $X=E$ then $\rk(N)\ge\ell$.
\end{lemma}

\begin{proof}
The set $F_i=E\setminus C_i$ is a flat of $M$ containing $E\setminus X$. The flat $A_k(F_i)$ of $N$ contains $A_k(E\setminus X)$ and all $\alpha_j$ with $j<i$, but not $\alpha_i$.
\end{proof}

\begin{lemma}\label{lem:concat}
Let $\sigma$ be a growth sequence on $X$ in which every word contains $v\in X$, and let $\sigma'$ be a growth sequence of the same degree on $X\setminus v$. Then the concatenation $\sigma\sigma'$ is a growth sequence on $X$.
\end{lemma}

\begin{proof}
No witness of $\sigma'$ contains $v$.
\end{proof}

\section{Connected matroids in degree three}\label{sec:connected}

In this section we work in $D=M^*$. Two elements lie in the same connected component if they are equal or lie in a common circuit, and $M$ and $D$ have the same components \cite[Section~4.1]{Ox}. We call a component of $D|_X$ \emph{nontrivial} if it is not a single coloop of $D|_X$, and write $\nu(X)=|X|-r_D(X)$. Thus $\nu(E)=r$.

\begin{lemma}[Ear extension]\label{lem:ear}
Let $D|_K$ be connected and let $\varnothing\ne Z\subsetneq K$ with $D|_Z$ connected. Among the circuits $C\subseteq K$ of $D$ meeting both $Z$ and $K\setminus Z$, choose one minimising $|C\setminus Z|$, and put $P=C\setminus Z$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $P$ is a circuit of $D/Z$.
\item $r_D(Z\cup P)=r_D(Z)+|P|-1$, and for every $u\in P$ each element of $P\setminus u$ is a coloop of $D|_{(Z\cup P)\setminus u}$.
\item $D|_{Z\cup P}$ is connected.
\end{enumerate}
\end{lemma}

\begin{proof}
Such a circuit $C$ exists because $D|_K$ is connected. (i) The set $P$ is dependent in $D/Z$. Let $P'\subseteq P$ be a circuit of $D/Z$ and let $C'$ be a circuit of $D$ with $C'\setminus Z=P'$. If $C'$ were disjoint from $Z$, then $C'=P'$ would be a proper subset of the circuit $C$. So $C'$ meets $Z$, and minimality gives $P'=P$. (ii) follows from (i), since $P\setminus u$ is independent in $D/Z$. (iii) A union of two intersecting connected sets is connected.
\end{proof}

Starting from any singleton $\set{v}\subseteq K$, where $D|_K$ is connected and $|K|\ge 2$, repeated application of Lemma~\ref{lem:ear} gives an \emph{ear chain} $\set{v}=Z_0\subset Z_1\subset\dots\subset Z_q=K$ with $Z_t=Z_{t-1}\cup P_t$. Each step raises $\nu$ by one and $\nu(\set{v})=0$, so $\nu(Z_t)=t$ and $q=\nu(K)$.

\begin{lemma}\label{lem:inner}
Suppose $D|_X$ has exactly one nontrivial component $K$, and let $v\in K$. There is a growth sequence of degree three on $X$ of length $h(\nu(X),2)$ in which every word contains $v$.
\end{lemma}

\begin{proof}
If $K=\set{v}$, then $v$ is a loop of $D$ and we take the single pair $(v^3,\set{v})$. Otherwise choose an ear chain from $v$ to $K$. For each $t$ pick $u_t\in P_t$ and a circuit $C_t\subseteq Z_t$ containing $v$ and $u_t$, and extend the independent set $C_t\setminus u_t$ to a basis $Y_t$ of $D|_{Z_t}$. Then $u_t\notin Y_t$ and $|Z_t\setminus Y_t|=t$. For $t=q,q-1,\dots,1$ in this order, list
\[
\bigl(vu_tw,\ C_t\cup C(w,Y_t)\bigr)\quad\text{for each } w\in Z_t\setminus(Y_t\cup u_t),
\qquad\text{and then}\qquad \bigl(vu_tu_t,\ C_t\bigr).
\]
Every witness in block $t$ is contained in $Y_t\cup\set{u_t,w}\subseteq Z_t$, where $w$ is the third letter of the current word if it differs from $u_t$. A word from an earlier block $t'>t$ contains $u_{t'}\in P_{t'}$, which lies outside $Z_t$. An earlier word $vu_tw'$ of the same block contains $w'$, which lies outside the current witness. Block $t$ has $t$ words, so the length is $\binom{q+1}{2}=h(\nu(X),2)$.
\end{proof}

\begin{lemma}\label{lem:outer}
If $D|_X$ has at most one nontrivial component, there is a growth sequence of degree three on $X$ of length $h(\nu(X),3)$.
\end{lemma}

\begin{proof}
We induct on $\nu=\nu(X)$. If $\nu=0$ take the empty sequence. Otherwise let $K$ be the nontrivial component. If $K$ is a single loop of $D$, let $v$ be that loop. If not, build an ear chain in $K$ from any starting point and choose $v$ in its last ear $P_q$. By Lemma~\ref{lem:ear}(ii) the elements of $P_q\setminus v$ are coloops of $D|_{X\setminus v}$, so $D|_{X\setminus v}$ has at most one nontrivial component, and $\nu(X\setminus v)=\nu-1$. Concatenate the sequence of Lemma~\ref{lem:inner} for $(X,v)$ with a sequence on $X\setminus v$ given by induction, using Lemma~\ref{lem:concat}. The length is $h(\nu,2)+h(\nu-1,3)=h(\nu,3)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
The dual $D$ is connected and $\nu(E)=r$. Lemmas~\ref{lem:outer} and~\ref{lem:growth} give the lower bound, and Lemma~\ref{lem:upper}(a) gives the upper bound.
\end{proof}

\begin{corollary}\label{cor:A}
Let $M$ be connected and $N$ a matroid on $\Sym^3(E)$. Then $N$ satisfies the flat condition and strong order multilinearity in the sense of \cite[Section~2.1]{JT} if and only if $N$ is multilinear of rank $h(r,3)$.
\end{corollary}

\begin{proof}
Strong order multilinearity means that each slice $N|_{\tau E}$ is a quotient of $M$, so the hypothesis of Lemma~\ref{lem:upper} holds and $\rk(N)\le h(r,3)$. With Theorem~\ref{thm:A} this gives equality. By \cite[Theorem~2.3(a)]{JT}, strong order multilinearity together with rank $h(r,3)$ implies multilinearity and the flat condition.
\end{proof}

This extends the corresponding equivalence, stated in dual form in \cite[Theorem~6.3]{JT}, from non-free uniform matroids to all connected matroids. As there, isomorphisms between slices of degree two play no role.

\begin{remark}\label{rem:disc}
Without connectivity, the flat condition alone need not give the lower bound. Let $M=U_{1,2}\oplus U_{1,2}$ with components $E_1,E_2$. Identify all words on $E_1$ with one point, all words on $E_2$ with a second, and all mixed words with a third, the three points being independent. The resulting matroid on $\Sym^3(E)$ satisfies the flat condition and has rank $3<4=h(2,3)$.
\end{remark}

\section{Classification in degree three}\label{sec:class}

\begin{lemma}[{compare \cite[Lemma~6.1]{JT}}]\label{lem:deg2}
For every $M$ and every $X\subseteq E$ there is a growth sequence of degree two on $X$ of length $h(\nu(X),2)$. Consequently every matroid has the Mason property in degree two \cite[Theorem~2.1]{JT}.
\end{lemma}

\begin{proof}
Induct on $\nu(X)$, the case $\nu(X)=0$ being empty. Choose $v\in X$ that is not a coloop of $D|_X$ and a basis $Y$ of $D|_{X\setminus v}$, and put $C_0=C(v,Y)$. List $(vw,\,C_0\cup C(w,Y))$ for each $w\in X\setminus(Y\cup v)$, then $(vv,\,C_0)$, and then a sequence on $X\setminus v$. There are $\nu(X)$ words containing $v$, and $\nu(X)+h(\nu(X)-1,2)=h(\nu(X),2)$. The last assertion follows from Lemmas~\ref{lem:growth} and~\ref{lem:upper}.
\end{proof}

\subsection{The positive direction}

\begin{proposition}\label{prop:plusone}
Let $k\ge 2$ and $M=M_1\oplus M_2$, where $M_1$ has rank $r_1$ and $M_2$ has rank one. Suppose that $M$ has the Mason property in degree $k-1$ and that there is a growth sequence of degree $k$ on $E(M_1)$ of length $h(r_1,k)$. Then $M$ has the Mason property in degree $k$.
\end{proposition}

\begin{proof}
Let $N$ be a $k$-th symmetric quasi-power satisfying the flat condition, let $E_i=E(M_i)$ and $b\in E_2$. By Lemma~\ref{lem:slice}, $N_{k-1}$ has rank $h(r,k-1)$, so $r_N(b\Sym^{k-1}(E))=h(r,k-1)$. All elements of $E_2$ are parallel to $b$, hence $r_N(A_k(E_2))=h(r,k-1)$. By Lemma~\ref{lem:growth}, $\rk(N/A_k(E_2))\ge h(r_1,k)$. Adding gives $\rk(N)\ge h(r,k-1)+h(r-1,k)=h(r,k)$, and Lemma~\ref{lem:upper} gives equality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}\textup{(a)}]
If $t=0$ there is nothing to prove, and if $t=1$ apply Theorem~\ref{thm:A}. If $t=2$, relabel so that $r_2=1$. Since $D|_{E(M_1)}=M_1^*$ is connected, Lemma~\ref{lem:outer} provides the required sequence, and Proposition~\ref{prop:plusone} applies, its degree-two hypothesis being supplied by Lemma~\ref{lem:deg2}.
\end{proof}

\subsection{The negative direction}

\begin{proof}[Proof of Theorem~\ref{thm:B}\textup{(b)}]
Here either $t\ge 3$, or $t=2$ and $r_1,r_2\ge 2$. Let $k\ge 3$, let $\Nzero$ be a $k$-th symmetric power of $M$, and write $E_i=E(M_i)$.

\smallskip\noindent\emph{Blocks.} The \emph{type} of a word is the vector $\delta=(\delta_1,\dots,\delta_t)$ counting its letters in each $E_i$. Let $W_\delta$ be the set of words of type $\delta$. For a basis $B=\bigsqcup_i B_i$ of $M$, replacing letters within components as in Lemma~\ref{lem:upper} shows that $W_\delta\cap\Sym^k(B)$ spans $W_\delta$. These sets partition the basis $\Sym^k(B)$ of $\Nzero$, so $\Nzero=\bigoplus_\delta \Nzero|_{W_\delta}$ and $\rk(\Nzero|_{W_\delta})=\prod_i h(r_i,\delta_i)$.

\smallskip\noindent\emph{Construction.} For $i\ne j$ and $1\le a\le k-1$, let $W_{ij}(a)$ be the block of words with $a$ letters in $E_i$ and $k-a$ letters in $E_j$. Let $\cU$ be the union of all these blocks and $R=r_{\Nzero}(\cU)$, so
\[
R=\sum_{i<j}\sum_{a=1}^{k-1}h(r_i,a)\,h(r_j,k-a).
\]
Define
\[
N=\Tr\bigl(\Nzero|_{\cU}\bigr)\oplus \Nzero|_{\Sym^k(E)\setminus\cU},
\]
where $\Tr$ denotes truncation to rank $R-1$. Then $\rk(N)=h(r,k)-1$, $N$ is a weak image of $\Nzero$, and $r_N(S)=r_{\Nzero}(S)$ whenever $r_{\Nzero}(S\cap\cU)\le R-1$.

\smallskip\noindent\emph{Slices.} Let $x\in E_l$. The words of $x\Sym^{k-1}(E)\cap\cU$ lie in the blocks $W_{lj}(a)$, and within $W_{lj}(a)$ they are spanned by $h(r_l,a-1)h(r_j,k-a)$ words. Therefore
\begin{multline*}
R-r_{\Nzero}\bigl(x\Sym^{k-1}(E)\cap\cU\bigr)\\
\ge\ \sum_{j\ne l}\sum_{a=1}^{k-1}h(r_l-1,a)\,h(r_j,k-a)\ +\ \sum_{\substack{i<j\\ l\notin\set{i,j}}}\sum_{a=1}^{k-1}h(r_i,a)\,h(r_j,k-a).
\end{multline*}
The second sum is positive if $t\ge 3$, and the first is positive if $r_l\ge 2$. Hence $N$ and $\Nzero$ agree on every slice through one letter, and so on every slice. In particular $N$ is a $k$-th symmetric quasi-power.

\smallskip\noindent\emph{Flat condition.} Let $F=\bigsqcup_i F_i$ be a flat, $s_i=r_i-r_M(F_i)$, and choose $B_i$ so that $B_i\cap F_i$ is a basis of $F_i$. As in Lemma~\ref{lem:upper}(b), $A_k(F)\cap W_{ij}(a)$ is spanned by the words of $\Sym^k(B)\cap W_{ij}(a)$ that meet $F$. So the corank of $A_k(F)\cap\cU$ in $\Nzero|_{\cU}$ is
\[
\gamma(F)=\sum_{i<j}\sum_{a=1}^{k-1}h(s_i,a)\,h(s_j,k-a).
\]
Let $\alpha\notin A_k(F)$. By Lemma~\ref{lem:full}, $\alpha\notin\cl_{\Nzero}A_k(F)$. If $\alpha\notin\cU$ the same holds in $N$. If $\alpha\in W_{ij}(a)$, then $s_i,s_j\ge 1$ and $\gamma(F)\ge k-1\ge 2$. Thus $r_{\Nzero}\bigl((A_k(F)\cap\cU)\cup\alpha\bigr)\le R-1$ and truncation does not affect this step.
\end{proof}

\begin{example}\label{ex:three}
Let $M$ be the free matroid on $\set{a,b,c}$ and $k=3$. Here $\cU=\set{aab,abb,aac,acc,bbc,bcc}$ is the unique circuit of $N$, and $\rk(N)=9$. This is the dual of the example in \cite[Theorem~4.1]{JT}. The same recipe applies verbatim to $U_{1,2}\oplus U_{1,2}\oplus U_{1,2}$ and to $U_{2,3}\oplus U_{2,3}$, neither of which has a coloop.
\end{example}

\begin{remark}\label{rem:vacuous}
The hypothesis in Theorem~\ref{thm:B}(b) cannot simply be dropped. The matroid $V_8\oplus U_{2,3}$ has the shape covered by (b). The V\'amos matroid $V_8$ has no second symmetric power \cite{Nak}, so neither does $V_8\oplus U_{2,3}$, because restricting a symmetric power to the words on a subset gives a symmetric power of the restriction \cite[Lemma~2.1]{HWW}. By Lemmas~\ref{lem:slice} and~\ref{lem:deg2}, $V_8\oplus U_{2,3}$ has no third symmetric quasi-power satisfying the flat condition, and therefore has the Mason property in degree three vacuously.
\end{remark}

\subsection{The role of slice isomorphisms}

The proof of Theorem~\ref{thm:B}(a) in the two-component case uses that all slices are isomorphic, through Lemma~\ref{lem:slice}. This dependence is genuine.

\begin{proposition}\label{prop:slices}
Let $M=M_1\oplus M_2$ with both summands connected and $r_2=1$, and suppose only that $N$ is multilinear and satisfies the flat condition in degree three.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $r_1=1$, then $\rk(N)=4=h(2,3)$.
\item If $r_1\ge 2$ and $M_1$ is representable over some field, then there exists such an $N$ of rank $h(r,3)-1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Pick $a\in E_1$ and $b\in E_2$. Every word is parallel to one of $a^3,a^2b,ab^2,b^3$. The pair $\set{a^2b,ab^2}$ is independent by multilinearity, $a^3\notin\cl_N A_3(E_2)$, and $b^3\notin\cl_N A_3(E_1)$. Hence the four words are independent.

(ii) Extend the field so that it is infinite, and let $V=V_1\oplus\langle b\rangle$, where $V_1$ is spanned by the vectors representing $M_1$. We identify elements of $E$ with their vectors and regard $\Sym V$ as a polynomial ring. Choose $g_1\in V_1$ outside the span of every hyperplane of $M_1$. Then choose $g_2\in\Sym^2V_1$ outside $g_1V_1$ and outside $H\cdot V_1$ for every hyperplane $H$ of $M_1$. These are proper subspaces because $r_1\ge 2$. Put $g=g_2+bg_1$ and $\kappa=bg$, and let $N$ be the matroid of the images of the words in $\Sym^3V/\langle\kappa\rangle$.

The form $g$ has degree one in $b$. If $g$ were reducible, some linear form $\ell\in V_1$ would divide both $g_1$ and $g_2$, contradicting $g_2\notin g_1V_1$. So $g$ is irreducible, and by unique factorisation $\kappa$ is not divisible by a product of two linear forms. Thus $\kappa\notin\tau V$ for every $\tau\in\Sym^2(E)$, and $N$ is multilinear.

Now let $F$ be a flat of $M$ and $I_F=F\cdot\Sym^2V$, which is spanned by $A_3(F)$. If $b\in F$ or $F=E_1$, then $\kappa\in I_F$. Otherwise $F$ is a proper flat of $M_1$, and the image of $\kappa$ in $\Sym^3(V/F)$ is $b\bar g_2+b^2\bar g_1$. Both terms are nonzero, as one sees by extending $F$ to a hyperplane of $M_1$. The image of any word is homogeneous in $b$, so it is not proportional to the image of $\kappa$. Hence no word outside $A_3(F)$ lies in $I_F+\langle\kappa\rangle$.
\end{proof}

In this example $r_N(b\Sym^2(E))=h(r,2)-1$, whereas $r_N(x\Sym^2(E))=h(r,2)$ for $x\in E_1$, because $b$ is the only linear factor of $\kappa$.

\section{Higher degrees}\label{sec:higher}

\begin{proposition}\label{prop:rank2}
Every matroid of rank at most two has the Mason property in every degree $k\ge 1$.
\end{proposition}

\begin{proof}
For $r\le 1$ this is immediate from multilinearity. Let $r=2$ and induct on $k$, the case $k=1$ being trivial. Pick $x\in E$, put $F=\cl_M(x)$ and pick $y\notin F$. By Lemma~\ref{lem:slice} and induction, $r_N(x\Sym^{k-1}(E))=k$. This set spans $A_k(F)$, and $y^k\notin A_k(F)$, so $\rk(N)\ge k+1=h(2,k)$.
\end{proof}

\subsection{Growth sequences for uniform matroids}

Let $M=U_{r,n}$ and $c=n-r$. Then $D=U_{c,n}$, and the nonempty cyclic sets of $D$ are exactly the sets with at least $c+1$ elements.

\begin{lemma}\label{lem:unif}
Let $\Phi\subseteq X\subseteq E$ with $|X|\ge c$, and let $j\ge 1$ with $|\Phi|+j\le c+2$. There are $h(|X|-c,j)$ pairs $(\beta_i,C_i)$ with $\beta_i\in\Sym^j(X)$ and $C_i\subseteq X$ such that $\Phi\cup\supp(\beta_i)\subseteq C_i$, $|C_i|\ge c+1$, and $\supp(\beta_{i'})\not\subseteq C_i$ for $i'<i$.
\end{lemma}

\begin{proof}
We induct on $j+|X|$. If $|X|=c$ the list is empty, so assume $|X|>c$.
\begin{itemize}
\item If $j=1$ and $|\Phi|\le c$, choose $Y$ with $\Phi\subseteq Y\subseteq X$ and $|Y|=c$, and list $(w,\,Y\cup w)$ for $w\in X\setminus Y$.
\item If $j=1$ and $|\Phi|=c+1$, pick $u\in\Phi$, list $(w,\,\Phi\cup w)$ for $w\in X\setminus\Phi$, and finish with $(u,\,\Phi)$.
\item If $j\ge 2$, then $|\Phi|\le c<|X|$. Pick $u\in X\setminus\Phi$. Take the list for $(X,\Phi\cup u,j-1)$ with each word multiplied by $u$, followed by the list for $(X\setminus u,\Phi,j)$. Both subproblems satisfy the hypotheses, and the length is $h(|X|-c,j-1)+h(|X|-c-1,j)=h(|X|-c,j)$.\qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of \textup{(ii)}$\Rightarrow$\textup{(iii)}$\Rightarrow$\textup{(i)} in Theorem~\ref{thm:C}]
Lemma~\ref{lem:unif} with $X=E$, $\Phi=\varnothing$ and $j=k$ gives a growth sequence of length $h(r,k)$. Apply Lemmas~\ref{lem:growth} and~\ref{lem:upper}.
\end{proof}

\begin{remark}\label{rem:count}
The threshold is sharp for growth sequences. Given a growth sequence for $U_{r,n}$, each witness can be shrunk to a subset of size $\max(|\supp(\alpha_i)|,c+1)$ containing $\supp(\alpha_i)$. Distinct steps have distinct witnesses, so the length is at most $\sum_{t=c+1}^{\max(k,c+1)}\binom nt$. For $c=k-2$ this equals $\binom nk+\binom n{k-1}=h(r,k)$. For $c=k-3$ and $r\ge 2$ it falls short of $h(r,k)=\binom{n+2}k$ by $\binom n{k-1}$. The bound concerns certificates using one flat per step and says nothing about certificates that intersect several sets $A_k(F)$, as in \cite[p.~553]{Mas}.
\end{remark}

\subsection{One-dimensional quotients}

Let $M$ be represented by vectors $(v_e)_{e\in E}$ spanning an $r$-dimensional space $V$ over a field of arbitrary characteristic. Extending scalars if necessary, we assume the field is infinite. For a flat $F$ we also write $F$ for its span in $V$, and put $I_F=F\cdot\Sym^{k-1}V$, so that $\Sym^kV/I_F=\Sym^k(V/F)$. The vectors $v_\alpha$ with $\alpha\in A_k(F)$ span $I_F$.

For $\varphi\in V^*$ and $j\ge 0$, let $\eps_\varphi^j\in(\Sym^jV)^*$ be the evaluation functional $v_1\cdots v_j\mapsto\varphi(v_1)\cdots\varphi(v_j)$. For $x\in V$ and $\lambda\in(\Sym^jV)^*$ define the contraction $(\partial_x\lambda)(g)=\lambda(xg)$. Then $\partial_x\eps_\varphi^j=\varphi(x)\eps_\varphi^{j-1}$, and the annihilator of $I_F$ is $I_F^\perp=\set{\lambda:\partial_x\lambda=0\text{ for all }x\in F}$. This formulation avoids identifying $(\Sym^jV)^*$ with $\Sym^jV^*$ in positive characteristic.

For each hyperplane $H$ of $M$ fix a nonzero $\varphi_H\in V^*$ with kernel $H$ and write $\eps_H^j=\eps_{\varphi_H}^j$, so that $I_H=\ker\eps_H^k$. Put
\[
L_j=\Span\set{\eps_H^j},\qquad K=L_k^\perp=\bigcap_H I_H\subseteq\Sym^kV .
\]
Let $m$ be the number of hyperplanes, $m_F$ the number containing a flat $F$, and $m_x=m_{\cl_M(x)}$.

\begin{lemma}\label{lem:dims}
Let $k\ge 2$ and assume that for every $x\in E$ the functionals $\set{\eps_H^{k-1}:x\notin H}$ are linearly independent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functionals $\set{\eps_H^k}$ are linearly independent, so $\dim K=h(r,k)-m$.
\item For a flat $F$ of corank $s$, the image $\bar K_F$ of $K$ in $\Sym^k(V/F)$ has dimension $h(s,k)-m_F$.
\item For $x\in E$, $\dim K-\dim\bigl(K\cap v_x\Sym^{k-1}V\bigr)=h(r-1,k)-m_x$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $\lambda=\sum_H a_H\eps_H^k$ and $\partial_{v_x}\lambda=0$, then $\sum_{x\notin H}a_H\varphi_H(v_x)\eps_H^{k-1}=0$, so $a_H=0$ whenever $x\notin H$. (a) Every hyperplane misses some $x$. (b) The annihilator of $\bar K_F$ in $\Sym^k(V/F)^*=I_F^\perp$ is $L_k\cap I_F^\perp$. Applying the observation to all $x\in F$ shows that only terms with $H\supseteq F$ survive, and these are independent by (a). (c) We have $v_xg\in K$ if and only if $g$ is annihilated by all $\eps_H^{k-1}$ with $x\notin H$. So the intersection has dimension $h(r,k-1)-(m-m_x)$, and subtracting from (a) gives the claim.
\end{proof}

\begin{lemma}\label{lem:quot}
Assume the hypothesis of Lemma~\ref{lem:dims}. Suppose further that $h(s,k)-m_F\ge 2$ for every flat $F$ of corank $s\ge 2$, and $h(r-1,k)>m_x$ for every $x\in E$. Then there is $\kappa\in K$ such that the images of the vectors $v_\alpha$ in $\Sym^kV/\langle\kappa\rangle$ form a $k$-th symmetric quasi-power of $M$ of rank $h(r,k)-1$ satisfying the flat condition.
\end{lemma}

\begin{proof}
Since the field is infinite, we can choose $\kappa\in K$ outside finitely many proper subspaces: the spaces $K\cap v_x\Sym^{k-1}V$, which are proper by Lemma~\ref{lem:dims}(c), and, for each flat $F$ of corank $s\ge 2$ and each word $\alpha$ on $E\setminus F$, the preimage in $K$ of the line spanned by the image of $v_\alpha$ in $\Sym^k(V/F)$, which is proper by Lemma~\ref{lem:dims}(b). Each slice $v_x\Sym^{k-1}V$ then maps injectively into the quotient, so the result agrees with the linear symmetric power on all slices and is a quasi-power. For $s\ge 2$, no word on $E\setminus F$ lies in $I_F+\langle\kappa\rangle$. For $s=1$ we have $\kappa\in I_F$.
\end{proof}

\begin{lemma}\label{lem:num}
Let $r\ge 3$, $c\ge 0$ and $k\ge c+3$. If $m_F\le\binom{s+c}{c+1}$ for every flat $F$ of corank $s\ge 1$, then both numerical hypotheses of Lemma~\ref{lem:quot} hold.
\end{lemma}

\begin{proof}
For $s\ge 2$,
\[
h(s,k)-m_F\ \ge\ \binom{s+c+2}{c+3}-\binom{s+c}{c+1}\ =\ \binom{s+c}{c+3}+2\binom{s+c}{c+2}\ \ge\ 2 .
\]
Moreover $h(r-1,k)=\binom{r+k-2}{r-2}>\binom{r+c-1}{r-2}=\binom{r-1+c}{c+1}\ge m_x$, using $r-2\ge 1$.
\end{proof}

\subsection{Independence of evaluation functionals}

\begin{lemma}\label{lem:indep}
Let $\cS$ be a family of hyperplanes of the represented matroid $M$, and let $a(\cS)$ be the number of parallel classes contained in $\bigcup\cS$. If $j\ge\max\bigl(1,\,a(\cS)-r+2\bigr)$, then the functionals $\set{\eps_H^j:H\in\cS}$ are linearly independent.
\end{lemma}

\begin{proof}
Induct on $|\cS|$. The case $|\cS|\le 1$ is clear. If $|\cS|\ge 2$, two distinct hyperplanes span $M$, so $a(\cS)\ge r$ and $j\ge 2$. Suppose $\sum_{H\in\cS}\lambda_H\eps_H^j=0$ and fix $H\in\cS$. Choose $G\in\cS\setminus\set{H}$ and $x\in G\setminus H$, and let $\cS_x=\set{H'\in\cS:x\notin H'}$. Then $H\in\cS_x$, $G\notin\cS_x$ and $a(\cS_x)\le a(\cS)-1$. Applying $\partial_{v_x}$ and the inductive hypothesis in degree $j-1$ gives $\lambda_H=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Put $c=n-r$ and let $k\ge c+3$. For $x\in E$, the family $\cS_x$ of hyperplanes missing $x$ has $a(\cS_x)\le n-1$, so Lemma~\ref{lem:indep} applies in every degree $j\ge c+1$, in particular $j=k-1$. Now let $F$ be a flat of corank $s\ge 1$. At most $n-r_M(F)=s+c$ parallel classes lie outside $F$. In each hyperplane containing $F$ choose $s-1$ parallel classes that are independent in $M/F$. Distinct hyperplanes receive distinct sets, so $m_F\le\binom{s+c}{s-1}=\binom{s+c}{c+1}$. Lemmas~\ref{lem:num} and~\ref{lem:quot} finish the proof.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:C}]
If $c=n-r\le k-3$, apply the proof of Theorem~\ref{thm:D} to a representation of $U_{r,n}$ in $\QQ^r$. This gives (i)$\Rightarrow$(ii).
\end{proof}

For non-uniform matroids the property can fail well below $n-r+3$.

\begin{example}\label{ex:k4}
Let $M=M(K_4)$, so $r=3$, $n=6$ and $c=3$, represented over any field. Theorem~\ref{thm:D} applies from $k=6$, but Lemma~\ref{lem:quot} already applies at $k=4$. Label the elements by the edges of $K_4$. There are seven lines, four with three points and three with two, and every point lies on three lines. So $h(3,4)-m=8$ and $h(2,4)-m_x=2$. Fix $x=12$. The lines missing $x$ are $\set{13,14,34}$, $\set{23,24,34}$, $\set{13,24}$ and $\set{14,23}$. In a relation among their functionals in degree three, contracting with $34$ leaves the two two-point lines, and contracting with $13$ leaves $\set{23,24,34}$ and $\set{14,23}$. Two distinct functionals are independent in every positive degree, so all four coefficients vanish. Hence $M(K_4)$ does not have the Mason property in degree four.
\end{example}

\section{Consequences and open questions}\label{sec:further}

\begin{proposition}\label{prop:restrict}
Let $X\subseteq E$. Every growth sequence for $M|_X$ on $X$ yields a growth sequence of the same length for $M$. Consequently, if $r_M(X)=r$ and $M|_X$ has a growth sequence of degree $k$ and length $h(r,k)$, then so does $M$. In particular this property is preserved by parallel extensions, and every rank-$r$ matroid containing $U_{r,r+k-2}$ as a restriction has the Mason property in degree $k\ge 2$.
\end{proposition}

\begin{proof}
Replace each witness $C\subseteq X$ by $C'=E\setminus\cl_M(X\setminus C)$. Since $X\setminus C$ is a flat of $M|_X$, we have $C'\cap X=C$, and $C'$ is cyclic in $M^*$. All supports lie in $X$, so the defining conditions persist. The last claim uses Lemma~\ref{lem:unif}.
\end{proof}

\begin{corollary}\label{cor:plusone}
Let $M=U_{r-1,n-1}\oplus U_{1,1}$ with $r\ge 4$ and $c=n-r$. For $k\ge 2$, $M$ has the Mason property in degree $k$ if and only if $c\ge k-2$.
\end{corollary}

\begin{proof}
The negative direction is Theorem~\ref{thm:D}. For the positive direction induct on $k$, starting from Lemma~\ref{lem:deg2}, and apply Proposition~\ref{prop:plusone} with the sequence of Lemma~\ref{lem:unif} for $U_{r-1,n-1}$, whose nullity is also $c$.
\end{proof}

Table~\ref{tab:summary} summarises what is known for representable matroids in degrees $k\ge 3$.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Matroid $M$ & Mason property in degree $k\ge 3$ & Reference\\
\midrule
$r\le 2$ & holds & Prop.~\ref{prop:rank2}\\
$t\ge 3$, or $t=2$ and $r_1,r_2\ge 2$ & fails & Thm.~\ref{thm:B}(b)\\
$U_{r,n}$, $r\ge 3$ & holds iff $n-r\ge k-2$ & Thm.~\ref{thm:C}\\
$U_{r-1,n-1}\oplus U_{1,1}$, $r\ge 4$ & holds iff $n-r\ge k-2$ & Cor.~\ref{cor:plusone}\\
remaining $M$ with $r\ge 3$ & holds for $k=3$; fails for $k\ge n-r+3$ & Thms.~\ref{thm:B}, \ref{thm:D}\\
\bottomrule
\end{tabular}
\caption{The Mason property for representable matroids. Here $t$ is the number of components and $n$ the number of parallel classes. The last row consists of the remaining matroids that are connected or have two components, one of rank one. The first two rows hold under the weaker hypotheses of the cited results.}
\label{tab:summary}
\end{table}

\begin{question}\label{q:exact}
For a connected non-uniform matroid of rank at least three, which invariant determines whether the Mason property holds in a given degree $k\ge 4$?
\end{question}

\begin{question}\label{q:interval}
For a fixed matroid $M$, is the set of degrees in which $M$ has the Mason property always an initial interval $\set{1,\dots,k_0}$ or all of the positive integers?
\end{question}

\begin{question}\label{q:none}
Is there a matroid with no $k$-th symmetric power that nevertheless has a $k$-th symmetric quasi-power satisfying the flat condition?
\end{question}

\section{Computational checks}\label{sec:checks}

The proofs do not depend on computation. As a safeguard, the accompanying script \texttt{anc/checks.py}, which uses only the Python standard library and exact arithmetic, tests the constructions on finite instances.
\begin{itemize}
\item All matroids on at most six elements are enumerated. The $97$ loopless ones pass Lemma~\ref{lem:deg2}; the $49$ connected ones pass the construction of Section~\ref{sec:connected}, with Lemma~\ref{lem:inner} tested from every starting element; and the $27$ with two components, one of rank one, pass the test for Theorem~\ref{thm:B}(a). The same construction is run on $150$ random $2$-connected multigraphs, $60$ sparse paving matroids, and their duals.
\item Lemma~\ref{lem:unif} is run on $99$ uniform instances with $k\le 8$.
\item The axioms of Definition~\ref{def:qp} are checked directly on ten instances of Theorem~\ref{thm:B}(b) in degrees three to five, with slice comparisons sampled on large slices. The same construction breaks the slices in three excluded cases.
\item Eleven one-dimensional quotients are built over each of $\mathbb F_{10007}$, $\mathbb F_{2^{12}}$ and $\mathbb F_{3^7}$, including Example~\ref{ex:k4} and the Fano matroid in degree seven. The dimensions in Lemma~\ref{lem:dims} are measured, and on the quotient vectors we check the flat condition together with either the axioms as above or, for larger instances, the ranks of the slices.
\item Lemma~\ref{lem:indep} is tested on $497$ families in characteristics two and three, Proposition~\ref{prop:slices}(ii) over the same three fields, and Proposition~\ref{prop:restrict} on $40$ instances.
\end{itemize}

\section*{Use of AI tools}
This work was carried out by the AI model Grok~5 (grok-5-beta) in Grok Build, at the request of the contributor, \href{https://orcid.org/0009-0000-7935-6525}{Kevin Cui (ORCID 0009-0000-7935-6525)}. The model selected the problem, discovered the results, developed the proofs, searched the literature, wrote verification code and drafted this text. A separate AI agent in the same project checked the proofs line by line, repeated the literature search and wrote the script \texttt{anc/checks.py}; its corrections were incorporated. No proof assistant was used, and the results have not undergone human peer review.

\end{document}